\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Novaes and Pereira's (2025) Torus Version of Hilbert's 16th Problem Has No Finite Bound: One 3D Polynomial Vector Field Has Infinitely Many Attracting Tori},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Infinitely many attracting tori in one polynomial vector field]{Novaes and Pereira's (2025) Torus Version of Hilbert's 16th Problem Has No Finite Bound: One 3D Polynomial Vector Field Has Infinitely Many Attracting Tori}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25741669}{December 29, 2026, 06:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/KDDCC.KBRQL}{mathpreprints.org/KDDCC.KBRQL}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Novaes and Pereira asked, as an extension of Hilbert's 16th problem, whether the number of normally hyperbolic invariant tori of codimension one of a polynomial vector field is bounded in terms of its degree. We prove that in every Euclidean space of dimension at least three there is no such bound once the degree is large enough. A single polynomial vector field of degree at most $159$ in three-dimensional space has infinitely many nested invariant two-dimensional tori in a bounded region, alternately attracting and repelling, and they accumulate on an invariant torus. For almost every value of a parameter in the construction, all sufficiently late tori of the sequence are smooth, the motion on each of them is smoothly conjugate to a linear flow with Diophantine frequencies, and the attraction or repulsion dominates the motion along the torus to every finite order. In each higher dimension there is likewise a single polynomial vector field with infinitely many smooth attracting invariant tori of codimension one. A second construction gives infinitely many smooth attracting tori for polynomial vector fields without equilibria, on the three-dimensional sphere and in three-dimensional space. The mechanism is a second-order averaged drift that has a simple zero in each of infinitely many frequency intervals.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/KDDCC.KBRQL}{mathpreprints.org/KDDCC.KBRQL} and \href{https://github.com/david44hello/paper_infinitely_many_attracting_tori/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 06:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25741669}{doi:10.5281/zenodo.25741669} (latest \href{https://doi.org/10.5281/zenodo.25741668}{25741668}) \textperiodcentered{} \href{https://github.com/david44hello/paper_infinitely_many_attracting_tori/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_infinitely_many_attracting_tori/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

The second part of Hilbert's 16th problem asks for a bound, in terms of the degree, for the number of limit cycles of a polynomial vector field in the plane. Novaes and Pereira \cite{Counting,NP} ask the same question for invariant tori in higher dimensions. For positive integers $d$, $m$ and $j$ let $N^d_j(m)$ be the supremum, over all polynomial vector fields of degree at most $m$ on $\mathbb R^{d+1}$, of the number of absolutely $j$-normally hyperbolic invariant $d$-tori. They ask whether $N^d_j(m)$ is finite \cite[Section~4.2]{Counting}, \cite[Sections~1.3 and~7]{NP}. For tori of higher codimension they show that no such bound can hold in general \cite[Section~7.1]{NP}, so codimension one is the case that remained. For $d=1$ the question contains the planar one, because every hyperbolic limit cycle is an absolutely $j$-normally hyperbolic invariant circle for every $j$, and because the maximal number of limit cycles is reached by hyperbolic ones \cite{GS}, see \cite[Section~1.3]{NP}. Conversely, such a circle is a hyperbolic limit cycle if it contains no equilibria. For $d=2$, Novaes and Pereira \cite{Counting} give lower bounds for the maximal number of normally hyperbolic tori, and Arakaki, Novaes and Pereira \cite{ANP} prove that this maximal number increases strictly with the degree if it is finite. We show that for every $d\ge2$ the answer is negative once the degree is large enough. In fact a single vector field can have infinitely many such tori.

We first fix the terms. Let $\mathcal T$ be an embedded $C^1$ torus that is invariant under a flow $\Phi_t$ on $M$, where $M$ is $\mathbb R^{d+1}$ or $S^3$, and let $j$ be a positive integer. As in \cite[Definition~1]{NP}, we call $\mathcal T$ \emph{absolutely $j$-normally hyperbolic} if there are constants $C,\lambda,\nu>0$ with
\[
 \|D\Phi_t|_{T\mathcal T}\|\le C e^{\lambda |t|}\quad(t\in\mathbb R),
 \qquad
 \|\overline{D\Phi_t}\|\le C e^{-\nu t}\quad(t\ge0),\qquad
 \nu>j\lambda .
\]
The bar denotes the induced map on the normal quotient $T_{\mathcal T}M/T\mathcal T$, with the Euclidean quotient metric. The constants may depend on the torus and on $j$. We use the same name if the bounds hold after reversing time. The torus is \emph{normally attracting}, or \emph{attracting} for short, if the bounds hold for $j=1$, and \emph{normally repelling}, or \emph{repelling}, if they hold for $j=1$ after reversing time. An invariant torus is \emph{locally maximal} if every full trajectory in a sufficiently small neighborhood belongs to it. A \emph{Diophantine linear flow} on a torus is a flow $x\mapsto x+t\omega$ in angular coordinates such that, for some $\gamma,\tau>0$, $|k\cdot\omega|\ge\gamma|k|^{-\tau}$ for all nonzero integer vectors $k$. Finally, let a sequence of disjoint two-tori lie in a product neighborhood of one side of a two-torus $\mathcal T_\infty$. We call it \emph{nested} if within this neighborhood each torus separates the preceding ones from $\mathcal T_\infty$. Convergence of tori is meant in the Hausdorff distance.

\begin{theorem}\label{thm:main}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item There is a polynomial vector field of degree at most $159$ on $\mathbb R^3$ with an infinite sequence of pairwise disjoint, nested, locally maximal invariant two-tori that are alternately attracting and repelling and converge to an invariant two-torus. The field can be chosen so that every torus of the sequence is $C^\infty$ and absolutely $j$-normally hyperbolic for every positive integer $j$, and the flow on it is smoothly conjugate to a Diophantine linear flow.
\item For every $d\ge2$ there is a polynomial vector field of degree at most $161\cdot2^{d-2}-2$ on $\mathbb R^{d+1}$ with infinitely many $C^\infty$ attracting invariant $d$-tori in a compact set, each of them absolutely $j$-normally hyperbolic for every positive integer $j$.
\item There are a polynomial vector field without zeros on $\mathbb R^3$ and a polynomial vector field on $\mathbb R^4$ that is tangent to the unit sphere $S^3$ and has no zeros there, such that each of these two flows, on $\mathbb R^3$ and on $S^3$, has infinitely many $C^\infty$ attracting invariant two-tori. Each of these tori is absolutely $j$-normally hyperbolic for every positive integer $j$, and the flow on it is smoothly conjugate to a Diophantine linear flow.
\end{enumerate}
\end{theorem}

Part (b) answers the question for all large degrees.

\begin{corollary}\label{cor:count}
$N^d_j(m)=\infty$ for all integers $d\ge2$, $j\ge1$ and $m\ge161\cdot2^{d-2}-2$.
\end{corollary}

For smaller degrees, and for $d=1$, Theorem~\ref{thm:main} says nothing. We give no bound for the degrees in part (c). The vector field in part (a) contains a real coefficient $c$, which ranges over a small interval. For every such $c$ and every fixed $j$, all sufficiently late tori of the sequence are absolutely $j$-normally hyperbolic. For almost every $c$, all sufficiently late tori are smooth and carry Diophantine linear flows, and then each of them is absolutely $j$-normally hyperbolic for all $j$ at once.

\paragraph{How a fixed degree produces infinitely many tori.}
We start with a slow radial coordinate $r>0$ and two angles of
relative frequency $1/r$. On each band $1/r=2N+s$, for $N$ a large
integer and $s$ near one of two fixed numbers, Poisson kernels
supply the Fourier harmonics needed to produce an order-two drift.
Their widths are proportional to $r$, so the harmonic of order $2N$
remains significant as the bands approach $r=0$. The limiting drift
is, up to a factor, a constant plus a multiple of $1/\sin(\pi s)$. For the chosen constants it has exactly
two zeros in the unit interval, both simple and with opposite stabilities. Averaging to order six leaves an error
small enough for a graph transform despite the angular shear.

Sections~\ref{sec:resonant-average} and
\ref{sec:small-shear-graph} construct the tori for every $c$ in a small
interval and show, for each fixed $j$, that all sufficiently late ones are absolutely $j$-normally hyperbolic. Section~\ref{sec:diophantine-tori} proves the stronger
simultaneous conclusion for almost every coefficient by a quantitative
circle conjugacy argument. The polynomial realization in
Section~\ref{sec:polytransfer} supplies the return-time comparison
used in the suspension, and raises the dimension, which gives part (b). Section~\ref{sec:nonsingular} changes the kernels
and the angular coordinate to avoid all equilibria, which gives part (c).

\section{Averaging on the two sequences of bands}\label{sec:resonant-average}

In this section time is the angle $\theta$, increasing at unit speed.
Both angles have period $2\pi$. We analyze
\begin{equation}\label{eq:band-start}
 \begin{aligned}
 \dot\varphi&=1/r,\\
 \dot r&=r^K\left(P_a(2\theta)\cos(2\varphi)
       +rP_a(2\theta+\pi)\sin(2\varphi)\right)+cr^{2K},\\
 a&=1-r,\qquad
 P_a(t)=\frac{1-a^2}{1-2a\cos t+a^2}
       =\sum_{n\in\mathbf Z}a^{|n|}e^{int}.
 \end{aligned}
\end{equation}
Take $K=16$ and $c$ in a small closed interval about
$c_*=-\pi e^{-2}/(4\sin(13\pi/14))$.
For large positive integers $N$ use
\[
 s=1/r-2N,\qquad \rho=(2N)^{-1},\qquad
 \eta=\rho^{K-3},\qquad \mu=\rho^{2K-2}.
\]
We work near either $s_*=13/14$ or $s_*=1/14$, always on fixed
intervals independent of $N$.

\paragraph{Return estimate.}
There are periodic changes of $(\varphi,s)$, leaving $\theta$ fixed,
of size $O(\eta)$ from the identity, for which the return from
$\theta=0$ to $2\pi$ takes the form
\begin{equation}\label{eq:band-return}
 (x,s)\longmapsto
 \big(x+\Omega_N(s)+e_N(x,s),\
       s+\mu F_N(s)+f_N(x,s)\big).
\end{equation}
Here $x$ is the new angular coordinate on the section, and dependence
on $c$ is understood. On a sufficiently small closed interval around
each $s_*$ and a slightly larger one we have
\begin{align}
 \Omega_N(s)&=2\pi(2N+s)+O(\eta^2),\qquad
 (e_N,f_N)=O(\eta^7),\label{eq:band-error}\\
 F_N(s)&\longrightarrow F(s)=
 -2\pi\left(c+\frac{\pi e^{-2}}{4\sin(\pi s)}\right).
 \label{eq:band-limit}
\end{align}
All bounds and convergence here hold with any fixed number of derivatives
in the section coordinates and $c$. The changes of coordinates obey the
same derivative convention, uniformly in real $\theta$.

\paragraph{Uniform solution of the averaging equations.}
Write $y=(\varphi,s)$, $\omega=2N+s$, $V_0=(\omega,0)$ and
$L=\partial_\theta+\omega\partial_\varphi$. In $y$ the perturbed
field is $V_0+V_1+V_2$, where $V_1=(0,h)$, $V_2=(0,-cr^{2K-2})$ and
\[
 h=2\operatorname{Re}\sum_{n\in\mathbf Z} b_n(s)e^{2i(n\theta+\varphi)},
 \qquad b_n=-\tfrac12 r^{K-2} a^{|n|}
        \big(1-ir(-1)^n\big).
\]
In complex variables a conjugated coefficient means the holomorphic
extension of its values on the real axis. On fixed small complex
discs about $s_*,c_*$ we have $r=\rho/(1+\rho s)$ and
$|a|\le 1-\rho/2$ for large $N$. Measure a series in
$e^{2i(n\theta+j\varphi)}$ by the sum of the suprema of the absolute
values of its coefficients on these discs. This norm is submultiplicative.
Thus $V_1=O(\eta)$ by a geometric sum, and $V_2=O(\mu)=O(\eta^2)$.
Shrinking the discs a fixed amount permits any fixed number of
$s,c$ derivatives by Cauchy's estimate.

For $|j|\le6$, $(n,j)\ne(0,0)$, the divisors
$2i(n+j(2N+s))$ are bounded away from zero uniformly in $n,N$ on the
discs, chosen sufficiently small. Indeed $js_*$ is nonintegral for
$1\le |j|\le6$. Hence for a zero-mean right side $B$ supported
on these modes the system
\[
 (L-DV_0)U=B,\qquad \langle U\rangle=0
\]
has a uniformly bounded inverse in this norm. Brackets denote the
mean over the two angles. Solve first $LU^s=B^s$ and then
$LU^\varphi=B^\varphi+U^s$ by division on each nonconstant mode.

For the details of the truncation, introduce a scalar $z$ and put
\[
 W=y+\sum_{q=1}^6 z^q U_q(\theta,y),\qquad
 A=V_0+\sum_{q=1}^6 z^q A_q(s).
\]
Use $W$ for the old coordinates as functions of the new ones. Require
the coefficients through order six in
\begin{equation}\label{eq:band-defect}
 V_0(W)+z V_1(\theta,W)+z^2V_2(W)
 -\partial_\theta W-D_yW\,A
\end{equation}
to vanish. At order $q$ this asks for
$(L-DV_0)U_q=B_q-A_q$, where $B_q$ is the coefficient computed
with $U_q,A_q$ omitted. Take $A_q=\langle B_q\rangle$ and solve
as above. In particular $B_1=V_1$ and $A_1=0$.
Inductively $B_q,U_q,A_q$ are $O(\eta^q)$ with $|j|\le q$.
Indeed $V_0$ is affine and all its terms cancel in the computation
of $B_q$. The remaining operations at this order use only products
and derivatives in $y$ of the earlier coefficients and of $V_1,V_2$.
The orders in each product add to $q$, counting each occurrence of
$V_i$ with weight $i$. The $\varphi$ frequencies add as well.
Only finitely many fixed shrinkages of the discs are needed. For
each fixed $N$ the original Fourier coefficients decay geometrically
in $|n|$, a property preserved with possibly smaller rate through
these steps, justifying termwise $\theta$ differentiation.

At $z=1$ the defect is $O(\eta^7)$ uniformly for real $\theta$ on
smaller fixed complex neighborhoods in $\varphi,s,c$. To see this,
the only appearances of the large angular speed or of a $\theta$
derivative are in the canceled coefficients. Taylor expansion of
$V_1,V_2$ through orders five and four in $W-y$, respectively,
leaves errors $O(\eta^7)$ there. The omitted products from the finite
expansions have at least this order. The finite $\varphi$ frequency
range gives the bounded strip in that angle. Since $D_y W=I+O(\eta)$,
the change is invertible on a smaller band (on the lift the correction
is Lipschitz with constant less than one). The transformed field is
therefore
\begin{equation}\label{eq:band-averaged}
 V_0+\sum_{q=2}^6 A_q(s)+O(\eta^7)
\end{equation}
with the same uniform derivative bounds.

\paragraph{The surviving radial drift.}
Set $U_1=(v,u)$, so $Lu=h$ and $Lv=u$. At second order,
\[
 A_2^s=-cr^{2K-2}+\langle h_s u+h_\varphi v\rangle .
\]
The shear term averages to zero since
$\langle (L u_\varphi)v\rangle=-\langle u_\varphi u\rangle=0$.
In the positive $\varphi$ mode the coefficient of $u$ is
$b_n/(2i(n+\omega))$. Pairing with the opposite mode and using
$r_s=-r^2$ gives
\[
 \langle h_s u\rangle=
 \sum_n\frac{\operatorname{Im}(\overline{b_n'} b_n)}{n+\omega}
 =-\frac{r^{2K-2}}4
       \sum_{n\in\mathbf Z}\frac{(-1)^n a^{2|n|}}{n+2N+s}.
\]
Indeed differentiation of the common real factor of $b_n$ contributes
only to the real part. The remaining imaginary part is
$r^{2K-4}a^{2|n|}r_s(-1)^n/4$.

The last sum tends to $\pi e^{-2}/\sin(\pi s)$ locally uniformly in
complex $s$. Reindex by $k=n+2N$. For fixed $k$ the
weight $a^{2|k-2N|}$ tends uniformly to $e^{-2}$. The weights have
modulus at most one and their total variation over all $k$ is bounded by
\[
 \frac{2|1-a^2|}{1-|a|^2}=O(1).
\]
Summation by parts against $(-1)^k$ therefore bounds the two tails
$|k|>M$ by $O(1/M)$, uniformly in $N$, since $(k+s)^{-1}$ has
supremum and total variation $O(1/M)$ on each tail. The limiting
alternating sum of $(k+s)^{-1}$ is $\pi/\sin(\pi s)$, for example by
integrating $\pi/((z+s)\sin(\pi z))$ on squares centered at zero
with half-integral half-side tending to infinity. On the horizontal
edges the cosecant decays exponentially, and on the vertical edges
its integral is bounded while $(z+s)^{-1}$ tends uniformly to zero.
Cauchy's estimates now give convergence of all fixed derivatives.

\paragraph{The return.}
Write $B_N(s)=\sum_{q=2}^6 A_q(s)$.
Since $\eta^3=o(\mu)$ and $r/\rho\to1$, the preceding calculation
gives $2\pi B_N^s/\mu\to F$ with all fixed derivatives. In the
autonomous truncation of \eqref{eq:band-averaged}, let $S(t;s)$ be
the radial solution starting at $s$. It satisfies
$S(t;s)=s+O(\mu)$ for $0\le t\le 2\pi$ with all fixed derivatives
of the error in $s,c$, by the integral equation on a smaller complex disc.
Define
\[
 F_N=\frac{S(2\pi;s)-s}{\mu},\qquad
 \Omega_N=\int_0^{2\pi}
 \big(2N+S(t;s)+B_N^\varphi(S(t;s))\big)\,dt .
\]
Thus $F_N=2\pi B_N^s/\mu+O(\mu)$ and
$\Omega_N=2\pi(2N+s)+O(\eta^2)$.
Restoring the remainder changes these two unscaled return coordinates
by $O(\eta^7)$, with all fixed derivatives. Indeed the field has
uniformly bounded positive-order state derivatives, since $2N$ is
an additive constant. Apply Gronwall's inequality over this fixed time
and then the differentiated variational equations, including $c$ as
a constant state. This proves \eqref{eq:band-return}--\eqref{eq:band-limit}.
At $c=c_*$ the derivative of $F$ at its zero is negative for $13/14$
and positive for $1/14$. These signs and the straddling of zero on
the respective intervals persist for $c$ in a fixed small neighborhood.

\section{Invariant circles and their suspensions}\label{sec:small-shear-graph}

We give the estimates on a section and in the time of the polynomial
field separately. The shear in one return need not be small.

\paragraph{The two return maps.}
Take $\rho=(2N)^{-1}$, $K=16$, $\eta=\rho^{K-3}$ and
$\mu=\rho^{2K-2}$. Thus $\eta^7=\rho^{91}=o(\mu^3)$.
Write $x$ for the transformed angle of \eqref{eq:band-return} and use the
scaled coordinate $s$ of the averaging calculation. The forward
map on either band, in a lift of the angular coordinate, is
\[
 (x,s)\longmapsto
 \big(x+\Omega_N(s)+e_N(x,s),\
      s+\mu F_N(s)+f_N(x,s)\big).
\]
We use $\Omega_N'=O(1)$, $\|(e_N,f_N)\|_{C^1}=o(\mu^3)$,
and convergence of $F_N$ in $C^1$ to
\[
 F(s)=-2\pi\left(c+\frac{\pi e^{-2}}{4\sin(\pi s)}\right).
\]
Use fixed sufficiently small closed intervals $I$ centered at
$13/14$ and $1/14$ respectively, with the estimates valid on
slightly larger bands. At $c=c_*$, $F$ has a simple zero of negative
derivative at $13/14$ and of positive derivative at $1/14$. The endpoint and derivative signs persist on shrinking the parameter interval about $c_*$. Take
the forward return in the first band and the inverse return in the
second. Denote the chosen map by $(X,S)$. It takes the strip
$\mathbb S^1\times I$ strictly inside itself for all large $N$.
On both strips there are constants $b,C>0$ independent of $N$ with
\begin{equation}\label{eq:small-shear-derivatives}
 |X_x-1|+|S_x|=o(\mu^3),\qquad |X_s|\le C,\qquad
 0<S_s\le 1-b\mu .
\end{equation}
Indeed the forward radial drift points strictly inwards at the
ends in the first case and outwards in the second, with margins
at least a fixed positive multiple of $\mu$. To invert in the
second case, fix the target angle and solve the first coordinate
equation for $x$ at each $s$. This is possible by strict monotonicity
and degree one. The second output is then strictly increasing in
$s$, with derivative $1+\mu F_N'(s)+o(\mu^3)$, and covers $I$.
The inverse Jacobian formula gives \eqref{eq:small-shear-derivatives}.

\paragraph{Graph transform.}
Consider continuous periodic functions $h$ into $I$ of Lipschitz
constant at most $L=\mu^2$, with the supremum metric.
The map $A_h(x)=X(x,h(x))$ is a degree-one circle homeomorphism,
since its lifted difference quotients are $1+O(\mu^2)$.
Define $Th$ by
\[
 (Th)(A_h(x))=S(x,h(x)).
\]
Its Lipschitz constant is at most
\[
 \big(o(\mu^3)+(1-b\mu)L\big)(1+O(\mu^2))< L.
\]
Comparing $Th$ and $Tk$ at $A_h(x)$, insert the value
$(Tk)(A_k(x))$. The resulting two differences are bounded in sum
by $(1-b\mu+CL)\|h-k\|_\infty$. Thus $T$ contracts this complete
space and has a unique fixed graph $h_N$. Its image lies in the
interior of $I$. For any point in the strip,
\[
 |S(x,s)-h_N(X(x,s))|
 \le(1-b\mu+CL)|s-h_N(x)|.
\]
Consequently the graph attracts the strip under the chosen map,
and any complete orbit remaining there belongs to the graph,
by applying the estimate from arbitrarily far in the past.

\paragraph{Regularity.}
Fix an integer $j\ge1$. We show $h_N$ is $C^j$ for every sufficiently
large $N$ depending on $j$. Start with the constant graph at the
midpoint of $I$ and iterate. These graphs are smooth. For
$2\le k\le j+1$, differentiating the defining identity for $Th$
$k$ times yields
\[
 (Th)^{(k)}(A_h(x))
 =
 \frac{ S_s-(Th)'(A_h(x))X_s}{(A_h'(x))^k}\,h^{(k)}(x)
 + R_k(x).
\]
The partial derivatives are evaluated at $(x,h(x))$. The remainder
uses derivatives of $X,S$ through order $k$, derivatives of $h,Th$
through order $k-1$ and inverse powers of $A_h'$. Indeed the top
derivative of the input graph occurs only in $S_s h^{(k)}$ on one
side and $(Th)' X_s h^{(k)}$ on the other. By
\eqref{eq:small-shear-derivatives} the absolute coefficient is at most
$(1-b\mu+CL)(1+O_k(\mu^2))\le1-b\mu/2$.
Induction gives uniform bounds over the iterates through order
$j+1$ for fixed $N$, since at each step the remainder is bounded
and the coefficient is strictly contracting. Compactness in $C^j$
and uniform convergence now prove the claim.

\paragraph{Suspension and actual-time rates.}
The graph suspends to an embedded invariant two-torus because the
angular section is a first-return section and the map on the graph
preserves orientation. The strip estimate makes the torus locally
maximal as an invariant set. Indeed in a sufficiently small tube
the section coordinate stays in the strip whenever an orbit crosses
the section, and the flow angle has positive speed in absolute value
bounded away from zero for fixed $N$. Thus the torus is isolated
among invariant tori, by invariance of domain. All the strict strip,
slope and contraction estimates persist under sufficiently small
$C^1$ perturbations at fixed $N$, by continuity of first returns in
a compact flow tube. This also gives persistence of the attracting
or repelling graph, with no common perturbation size asserted.

For the chosen time direction let $\tau(x)>0$ be the actual return
duration on the invariant graph. Write $\tau_-,\tau_+$ for its minimum
and maximum. We use the roof estimate $\tau_+/\tau_-=O(1)$.
Constants in the following norm comparisons may depend on $N$.
On the section the derivative tangent to the graph and its reciprocal
are bounded by $1+C_1\mu^2$ with an absolute-in-$N$ constant $C_1$.
In quotient coordinates $\Delta s-h_N'(x)\Delta x$ the normal
derivative is
\[
 S_s-h_N'(A_{h_N}(x))X_s ,
\]
of absolute value at most $1-b\mu/2$.
The quotient by the tangent plane of the suspended torus is identified
at the section with this normal quotient. The derivative of return
time adds only a flow-direction vector, which vanishes in the quotient.

For clarity, differentiate the identity that flow for time $\tau(x)$
takes the point on the graph over $x$ to the one over $A_{h_N}(x)$.
In the tangent frame given by the derivative of the parametrized
section graph and the velocity, the fixed-time derivative for this
flight has matrix
\[
 \begin{pmatrix} A_{h_N}'(x)&0\\ -\tau'(x)&1\end{pmatrix}.
\]
Here $\tau'$ is bounded for fixed $N$. Products for $m$ complete
flights, as well as their inverses, therefore have norm at most
$C_N(1+m)(1+C_1\mu^2)^m$ after increasing $C_1$ if necessary.
Initial and terminal partial flights have bounded derivative and
inverse derivative by compactness at fixed $N$.
For elapsed positive time $t$ the number of complete flights lies
between $t/\tau_+-2$ and $t/\tau_-$. Absorbing the linear factor
into $C_N e^{m\mu^2}$ gives a tangent growth bound in both time
directions with exponent $(C_1+1)\mu^2/\tau_-$.
The forward quotient contracts with exponent at least
$b\mu/(2\tau_+)$. The same bounds up to constant factors hold
in ambient Euclidean norms, since all these coordinates are regular
on the compact torus and the quotient norm agrees with the norm
of orthogonal projection to the normal space. For every fixed
finite $j$ the contraction exponent exceeds $j$ times the tangent
exponent for all sufficiently large $N$. This proves absolute
$j$-normal hyperbolicity in the sense of Novaes and Pereira,
Definition~1, in forward time at $13/14$ and reversed time at $1/14$.

\section{Quasiperiodic motion for almost every parameter}
\label{sec:diophantine-tori}

Fix a sufficiently small nontrivial closed interval of coefficients
$c$ about $c_*$. For Lebesgue almost every $c$ in this interval, on
\emph{both} sequences of tori for all sufficiently large $N$ the flow
is smoothly conjugate in actual time to a constant Diophantine flow.
Each of these tori is smooth and absolutely normally hyperbolic
to every finite order. The threshold here depends on $c$.

We give the local circle linearization estimate explicitly to
track the dependence on the Diophantine constant. All lifts in the
circle argument use period one. Write $\|t\|_{\mathbf Z}$ for
distance to an integer, and use the real translation number of
a lift, namely $\lim_{m\to\infty}(T^m(u)-u)/m$. We use the elementary
Poincar\'e facts that it is continuous in the uniform topology,
invariant under conjugacy by degree-one lifts and lies between the
extreme displacements. Indeed the maximum and minimum displacements
of iterates are subadditive and superadditive respectively, and
differ by at most one by monotonicity and periodicity. Division
by $m$ proves existence and continuity by uniform approximation.
Conjugacy changes iterate displacements by a bounded amount.

\paragraph{A quantitative local estimate.}
For sufficiently large $M_0$, let $T(u)=u+\alpha+g(u)$ be a
$C^{48}$ orientation-preserving circle diffeomorphism lift with
translation number $\alpha$. Suppose
\begin{equation}\label{eq:dioph-lin}
 \|k\alpha\|_{\mathbf Z}\ge M_0^{-1} k^{-2}\quad(k\ge1),
 \qquad \|g\|_\infty\le M_0^{-20},\qquad
 \|g\|_{C^{48}}\le M_0^{12}.
\end{equation}
There is a $C^1$ conjugacy to translation by $\alpha$ with both
Lipschitz constants at most $1+O(M_0^{-15})$, uniformly in the
data. For smooth $T$ the conjugacy is smooth.

Here are details of a Fourier iteration proving this estimate.
At a step with cutoff $M$ assume the two bounds on $g$ with
$M$ replacing $M_0$, starting at $M=M_0$. Set
\[
 v(u)=\sum_{0<|k|\le M}
 \frac{\widehat g(k)e^{2\pi iku}}{e^{2\pi ik\alpha}-1},
 \qquad h(u)=u+v(u).
\]
The reciprocal divisors are bounded by $C M_0 |k|^2$, and $M_0\le M$.
Thus $\|v\|_\infty=O(M^{-16})$, $\|v'\|_\infty=O(M^{-15})$,
and, for every available integer $r\ge 1$,
$\|v\|_{C^r}\le C_r M^4\|g\|_{C^r}$ by applying the same sum
to $g^{(r)}$ and lower derivatives. In particular $h$ is invertible.
Splitting the Fourier series at $M$ and using the $48$-th derivative
on the tail gives $\|g'\|_\infty=O(M^{-18})$ and a tail of size
$O(M^{-35})$ in supremum norm. Consequently
\[
 T(h(u))-h(u+\alpha)
   =\widehat g(0)+g(u+v(u))-g(u)
       +\sum_{|k|>M}\widehat g(k)e^{2\pi iku}.
\]
The left side has a zero, since a strict sign would force the
translation number of $h^{-1}Th$ to differ from $\alpha$.
Thus the absolute constant term is bounded by the supremum norm
of the other terms on the right. Writing
$h^{-1}Th(u)=u+\alpha+\widetilde g(u)$ and using the Lipschitz
bound for $h^{-1}$ gives $\|\widetilde g\|_\infty=O(M^{-34})$.

For each available $r\ge2$ we also have
\begin{equation}\label{eq:dioph-high}
 1+\|\widetilde g\|_{C^r}\le C_r M^4(1+\|g\|_{C^r}).
\end{equation}
To see this put $H=M^4(1+\|g\|_{C^r})$.
The derivatives of orders $1\le j\le r$ of $h,T$ have bounds
$C_r H^{(j-1)/(r-1)}$. Indeed the first derivatives are bounded
and the highest are $O_r(H)$. Interpolate by Taylor expansion of
the first derivative at $r-1$ equally spaced points starting at
the evaluation point with spacing $H^{-1/(r-1)}$, solving the
fixed Vandermonde system for the scaled coefficients. The scaled
remainders are bounded by the highest-derivative estimate. These
bounds pass to $h^{-1}$ by differentiating $h\circ h^{-1}$
successively and using $h'\ge1/2$. They pass to compositions
since in a term with outer derivative of order $\ell$ and inner
orders $j_i$ summing to $j$, the weights satisfy
$(\ell-1)+\sum_i(j_i-1)=j-1$. This proves \eqref{eq:dioph-high}.

With $r=48$ the new high norm is $O(M^{16})$.
Both bounds therefore hold at the next cutoff $M^{3/2}$.
Iterate with $M_i=M_0^{(3/2)^i}$. The successive changes $h_i$
have summable $C^1$ deviations from the identity with sum
$O(M_0^{-15})$. The products $h_0\circ\cdots\circ h_i$ converge
uniformly by their bounded Lipschitz constants. Their derivatives
converge uniformly too: in the chain rule product each fixed
factor converges by uniform convergence of the corresponding
tail compositions, and factors beyond a fixed index have product
uniformly near one. Derivatives stay between $1-O(M_0^{-15})$
and $1+O(M_0^{-15})$. Passing to the limit proves the conjugacy.

If $T$ is smooth, \eqref{eq:dioph-high} yields
$1+\|g_i\|_{C^r}=O_r(M_i^9)$ for each fixed $r$, with constants
now allowed to depend on $T,M_0$. Indeed $\prod_{\ell<i} M_\ell^4
\le M_i^8$ and $C_r^i=O_r(M_i)$. The supremum bounds improve to
$O_p(M_i^{-p})$ for every $p$. Given such a bound with $p\ge20$,
choose $r>2p+12$ to bound the tail and its derivative by
$O_p(M_i^{-2p})$. The same low-frequency estimate and constant
term argument give the next supremum bound $O_p(M_i^{6-2p})$,
improving $p$ to $(2p-6)2/3$ in terms of $M_{i+1}$.
Starting at $20$ these exponents tend to infinity.
It follows that $\|v_i\|_{C^j}=O_{j,p}(M_i^{j+4-p})$
for each $j$, hence the deviations are summable in every fixed
norm. For completeness, in the inverse products, which append
$h_i^{-1}$ on the left, the chain rule at order $j$ multiplies
the previous highest derivative by $1+O(\|v_i\|_{C^1})$ and adds
terms bounded by $C_j\|v_i\|_{C^j}$ once the lower derivatives
are bounded. Here the same small bounds hold for inverse
deviations by implicit differentiation for large $i$.
Induction gives bounded derivatives at all orders.
Compactness in each lower norm and uniqueness of the uniform
limit give a smooth inverse, hence a smooth conjugacy.

\paragraph{A parameter for the rotations.}
In either band denote by $s_N(c)$ the zero of $F_N(s,c)$.
It is simple, stays in the interior, and has derivative in $c$
bounded above in absolute value and away from zero, by
\eqref{eq:band-limit}. Its derivatives of each fixed order are
bounded. For the chosen time direction use
\[
 \beta=\pm\big(\Omega_N(s_N(c),c)/(2\pi)-2N\big)
\]
with the minus sign for the inverse map. This defines uniformly
bi-Lipschitz coordinates on the parameter interval, by
\eqref{eq:band-error} and the implicit function theorem.

We check the estimates needed on the invariant graph, without
assuming differentiable dependence of that graph on parameters.
Center the radial coordinate at $s_N(c)$ by writing $w=s-s_N(c)$.
On a common smaller strip $|w|\le d_0$ the chosen map now reads
\[
 X=x+U(w,c)+e(x,w,c),\qquad
 W=w+\mu V(w,c)+f(x,w,c).
\]
Here $V(0,c)=0$, $V_w\le-b<0$, $U(0,c)=2\pi\beta$ modulo a
fixed multiple of $2\pi$, and all derivatives of positive order
of $U,V$ are bounded at each fixed order uniformly in $N$.
The errors are $o(\mu^3)$ at every fixed order, including derivatives
in $c$. For the inverse map let $\mu V^{\mathrm f}(w,c)$ be the radial displacement of the
forward map, so that $V^{\mathrm f}_w>0$ in this band. First invert the error-free radial map
$w\mapsto w+\mu V^{\mathrm f}(w,c)$ and subtract the angular shift evaluated
at that inverse. Then $V$ is $-V^{\mathrm f}$ evaluated at the inverse, so its derivatives are
bounded. Adding the errors changes this inverse map by $o(\mu^3)$
in all fixed norms by implicit differentiation on a slightly
larger strip, since the inverse Jacobians are uniformly bounded.

Write the centered invariant graph as $w=k_c(x)$. Then
\begin{equation}\label{eq:dioph-graph}
 \|k_c\|_{C^{48}}=O(\mu^2),\qquad
 \|k_c-k_{c'}\|_\infty\le C\mu |c-c'|.
\end{equation}
Indeed iterate the graph transform from zero. The supremum bound
follows from the $o(\mu^3)$ displacement at zero and contraction
by $1-b\mu/2$, and the slope bound was proved above. For each
$2\le j\le48$ the remainder in the differentiated graph identity
is $O_j(\mu^3)$ if the lower derivatives of both graphs are
$O(\mu^2)$. Terms involving the errors obey that bound. All other
remainder terms from $V$ contain the factor $\mu$ and an input
derivative. In the angular composition each remaining term beyond
the two principal terms contains an output derivative and at least
one input derivative, both $O(\mu^2)$. The highest coefficient
contracts by $1-b\mu/2$, proving the asserted bound by induction
and compactness using one further derivative. For the second
estimate compare the two transforms on the same fixed graph
$k_{c'}$. The change in $W$ is $O(\mu^3)|c-c'|$ since
$V_c(0,c)=0$, and that in $X$ costs at most
$O(\mu^2)|c-c'|$ after multiplication by the slope bound.
The contraction estimate proves \eqref{eq:dioph-graph}.

Thus in coordinate $u=x/(2\pi)$, removing the fixed integer
translation, the circle lift on this graph is
\[
 T_\beta(u)=u+\beta+p_\beta(u),\qquad
 \|p_\beta\|_{C^{48}}\le C\mu^2,\qquad
 \|p_\beta-p_{\beta'}\|_\infty\le C\mu|\beta-\beta'|.
\]
For the last inequality use bounded mixed derivatives of $U$
in $U(k_c,c)-U(0,c)$ together with \eqref{eq:dioph-graph}.

\paragraph{Length of the exceptional set.}
Write $\alpha(\beta)$ for the translation number. It is continuous
and $|\alpha(\beta)-\beta|\le C\mu^2$. In the bounded interval
of attained frequencies those failing
$\|k\alpha\|_{\mathbf Z}\ge N^{-2}k^{-2}$ for some $k\ge1$
have total length $O(N^{-2})$, by summing $O(k+1)$ intervals
of length $2N^{-2} k^{-3}$ at each $k$.
On the closed set of good parameters the local estimate applies
with $M_0=N^2$ and $g=\beta-\alpha(\beta)+p_\beta$, since
$\mu^2=(2N)^{-60}$. For any good $\beta$ conjugate both its lift
and the lift at $\beta'$ by the conjugacy for $\beta$. The extreme
displacement bound gives
\[
 |\alpha(\beta')-\alpha(\beta)|
 \le(1+O(N^{-30}))(1+C\mu)|\beta'-\beta|.
\]
The image of the good set has length at least the length of
the $\beta$ interval minus $O(\mu^2+N^{-2})$. Since the displayed
Lipschitz bound holds on that set, its own length is at least
the length of the interval minus $O(N^{-2})$. Passing back to
$c$ preserves this exceptional length estimate. Summing over
both bands and all large $N$, the first Borel--Cantelli lemma
gives good frequencies in both bands eventually for almost every $c$.

\paragraph{Smoothness and the original clock.}
Fix any one of these good circles. The $C^1$ conjugacy bounds the
tangent derivatives of all positive and negative iterates by one
constant. This upgrades the invariant graph to $C^\infty$.
Indeed fix any $j\ge2$. In the differentiated graph identity for
the $m$-th iterate the numerator of the highest coefficient at the
fixed graph is the product of the normal quotient factors and
the denominator is the $j$-th power of the tangent derivative
in the base coordinate. Thus its absolute value tends uniformly
to zero as $m\to\infty$. Fix $m$ making it less than $1/2$.
The original smooth graph iterates converge in $C^1$ by their
uniform $C^2$ bound at this fixed sufficiently large $N$ and
uniform convergence. Hence the coefficient for steps of length
$m$ along these iterates is eventually bounded by $3/4$,
by continuity in the two first jets. Induction on $j$ bounds the
remainders by the lower derivative bounds, and iteration along
each residue class modulo $m$ bounds the $j$-th derivatives.
This works at every order, and compactness proves smoothness.

The circle map is now smooth, so the smooth part of the local
estimate applies. In its rotation coordinate let $\tau(u)$ be the
actual smooth positive return duration and $\bar\tau$ its mean.
The equation
\[
 v(u+\alpha)-v(u)=\tau(u)-\bar\tau
\]
has a smooth periodic solution by Fourier division, since the
reciprocal divisors grow at most quadratically and the Fourier
coefficients decay faster than every power. Adding $v(u)$ to
the suspension time identifies this flow smoothly with the
constant-roof suspension, a linear flow with frequencies
$(1,\alpha)/\bar\tau$ in unit-period coordinates. Reversing
the chosen time direction if necessary only changes the overall
sign. All tangent derivatives of the flow of order one are
therefore bounded uniformly in time on this torus. The normal
contraction in the chosen direction is exponential as before, with some exponent $\nu>0$.
For each $j$ every $\lambda$ with $0<\lambda<\nu/j$ is therefore admissible.
This proves absolute $j$-normal hyperbolicity for every $j$ on each good torus.

\section{Polynomial realization and higher dimensions}
\label{sec:polytransfer}

\paragraph{A polynomial on three-space.}
Write the coordinates as $X,Y,Z$, and set
\[
 B=X^2+Y^2,\quad U=B-3,\quad V=U^2+Z^2,\quad r=V-1,\quad a=1-r .
\]
For $|r|<1/2$ we have $B>0$. The angles
$\theta=\arg(X+iY)$ and $\varphi=\arg(U+iZ)$ together with $r$
give product coordinates on this collar. Indeed
$U+iZ=\sqrt{1+r}\,e^{i\varphi}$ and $X+iY=\sqrt{3+U}\,e^{i\theta}$.
Use the following polynomials:
\[
 D_\pm=B(1+a^2)\mp 2a(X^2-Y^2),\qquad
 W=4BrV^2D_+D_- .
\]
In $0<r<1/2$ both $D_\pm$ are strictly positive. Define there
\[
 g=r^K(1-a^2)\frac B V
 \left(\frac{U^2-Z^2}{D_+}+\frac{2rUZ}{D_-}\right)+cr^{2K}.
\]
This is precisely the radial right hand side of \eqref{eq:band-start}.
Put
\[
 Q=\frac{Ug}{2V}-\frac Zr,\qquad
 \begin{pmatrix}\dot X\\ \dot Y\\ \dot Z\end{pmatrix}
 =W\begin{pmatrix}
 XQ/(2B)-Y\\ YQ/(2B)+X\\ Zg/(2V)+U/r
 \end{pmatrix}.
\]
All denominators cancel. Use the resulting polynomials on the whole
space. Their degrees are at most $159$: $D_\pm$ have degree at most
$10$, $W$ at most $34$, and the $cr^{32}$ terms have degree at most
$34+128+1-4=159$ in the last component and
$34+128+2+1-4-2=159$ in the first two. For the other terms,
$W(g-cr^{32})$ has degree at most $34+64+8+2-4+7-10=101$
using the displayed factors and cancellation with $D_\pm$. The remaining terms, such as $WY$ and $WXZ/(2Br)$, have degree at most $35$.
Direct differentiation gives
\[
 \dot\theta=W,\qquad \dot\varphi=W/r,\qquad \dot r=Wg .
\]
In particular $r=0$ is invariant by polynomial continuation, and on
the positive collar the angular equations are exactly those of
Section~\ref{sec:resonant-average}.

\paragraph{Return times and separation.}
Fix a sufficiently small closed parameter interval about $c_*$
so that both bands retain strict inward or outward drift at the ends
and strict derivative sign throughout, with margins independent of $c$.
The simple zeros can move within the bands. Use the section and
suspensions of Section~\ref{sec:small-shear-graph}.
Over a whole flight on each torus, $1/r-2N$ stays in a slightly
larger interval about the corresponding $s_*$, still compactly
contained in $(0,1)$ and disjoint from the other interval.
Indeed the transformed radial equation has drift $O(\mu)$ over
one turn and the change in this coordinate is $O(\eta)$.
Hence the tori are in disjoint shells and $r/\rho\to1$ uniformly.
Since
\[
 D_\pm/B=r^2+2(1-r)(1\mp\cos(2\theta)),
\]
the positive speed $W$ on either shell is comparable uniformly to
\[
 \rho\,\big(\rho^2+1-\cos(2\theta)\big)
        \big(\rho^2+1+\cos(2\theta)\big).
\]
Integrating the reciprocal in $\theta$ over one turn gives the
required bounded ratio of the longest and shortest return durations
on each torus, also for the reversed direction.

Each suspended torus projects onto the angular torus with degree
one up to orientation. Indeed $\theta$ fibers the suspension over
the circle, and on one section the $\varphi$ projection of the
invariant circle has degree one by its graph description and the
near-identity change of coordinates. These two degrees give absolute
degree one on the torus, by using a fiber and a loop going once
around the base as homology generators.
Consequently these surfaces converge in Hausdorff distance to $r=0$.
Each separates the two ends of its shell: a segment at fixed
regular angular value crossing the shell has odd intersection number,
and all paths between the boundary tori have the same parity, since
a closed loop in the shell deforms into its boundary.
The surfaces are therefore nested in the collar, alternating in
stability as the radial coordinate decreases. Taking $c$ as in Section~\ref{sec:diophantine-tori}
and omitting finitely many tori proves part (a) of Theorem~\ref{thm:main}.

\paragraph{Raising the dimension.}
We give an exact lift, related to the dimension increase in
\cite[Theorem~C and Section~7]{NP}. Suppose $\dot y=G(y)$ in $\mathbb R^p$ has
the indicated tori in a common compact set. Introduce $(u,v)$ in
place of $y_1$, with $L=u^2+v^2$, $y_1=L-b$, taking $b$ so large that
$y_1+b>1$ throughout this set. Use
\[
 \dot u=uG_1(y)-v,\quad \dot v=vG_1(y)+u,\qquad
 \dot y_i=2L G_i(y)\quad(2\le i\le p).
\]
This polynomial field has degree at most $2\deg G+2$.
On the collar in question the equations are exactly
$\dot y=2(y_1+b)G(y)$ and $\dot{\arg}(u+iv)=1$.
Every torus lifts to its product with a circle, with the same
codimension. Compactness of the union's closure and local maximality
of each invariant torus persist.

For clarity, a time multiplier $m(y)=2(y_1+b)$ on this compact set
lies between fixed constants $l>0$ and $h<\infty$.
Writing $\Phi_t$ for the old flow, the new old-time coordinate $T$
is determined by
\[
 t=\int_0^T m(\Phi_\sigma y)^{-1}\,d\sigma .
\]
For $t\ge0$, $lt\le T\le ht$, with corresponding absolute-value
bounds for negative time. Differentiation in the starting point adds
a vector along the flow in the derivative of $\Phi_{T(t,y)}y$,
so a quotient contraction exponent $\nu$ becomes at least $l\nu$.
If old tangent growth is at most $C e^{\lambda|t|}$ with $\lambda>0$,
implicit differentiation along the torus bounds the extra term by
a constant times $1+\int_0^{|T|}e^{\lambda s}\,ds$. Thus $h\lambda$
is a valid new tangent exponent. The independent angular factor
has bounded derivatives. In particular divergence of the ratio
of normal contraction to tangent growth exponents is preserved,
as is domination at all finite orders when the tangent exponent
can be arbitrarily small on an individual torus.
Starting from the field in three-space, of degree at most $159=161\cdot2^{0}-2$, iteration gives
the asserted field on $\mathbb R^{d+1}$, of degree at most $161\cdot2^{d-2}-2$, because
$2(161\cdot2^{d-2}-2)+2=161\cdot2^{d-1}-2$. This proves part (b) of Theorem~\ref{thm:main}
and Corollary~\ref{cor:count}.

\section{A nowhere vanishing field in three dimensions}
\label{sec:nonsingular}

We give a second example in which even the limiting torus is free of
equilibria. A single nowhere vanishing polynomial vector field tangent
to the unit three-sphere has infinitely many disjoint normally attracting
two-tori accumulating on a regular invariant two-torus. The same holds
in three-space, with all these tori in a common compact set. As before,
each fixed finite order of normal domination holds on the tail of the
sequence. We use just the attracting band near $s_*=13/14$.

\paragraph{One kernel.}
Use $K=16$, $a=(1+r)(1-r)^2$, $M=(1-r^2)^2$, and
$b=(1-a^2)/r$, a polynomial with $b(0)=2$. In $\theta$-time, for
small positive $r$, replace \eqref{eq:band-start} by
\begin{equation}\label{eq:nonsingular-angles}
 \begin{aligned}
 \varphi'&=1/r+r^{119}/b^2,\\
 r'&=M\big[r^K P_a(2\theta)
       \big(\cos(2\varphi)-r\sin(2\varphi)\big)+cr^{2K}\big].
 \end{aligned}
\end{equation}
Keep $s,\rho,\eta,\mu$ as in Section~\ref{sec:resonant-average}.
We allow $c$ to vary on a bounded interval specified below.
The angular correction is $O(\rho^{119})$ on the same complex
$s$ discs and can be included directly in the remainder. The radial
coefficient of $e^{2i(n\theta+\varphi)}$ in $s'$ is now
\[
 b_n=-\tfrac12 M r^{K-2} a^{|n|}(1+ir).
\]
Since $a=1-r+O(r^2)$, the bound $|a|\le1-\rho/2$ still holds.
The homological equations and their estimates are unchanged.
The real factor $M$ contributes no imaginary part when differentiated.
Thus the second-order radial term is
\[
 r^{2K-2}\left[-cM+\frac{M^2}{4}
        \sum_{n\in\mathbf Z}\frac{a^{2|n|}}{n+2N+s}\right].
\]
Here the sign reverses in the sum because the sine coefficient is
negative, and there is no shift by $\pi$.

The sum now tends locally uniformly on the complex discs to
\[
 \pi e^{-2}\cot(\pi s)+C_0,\qquad
 C_0=\int_0^\infty
       \frac{e^{-2|x-1|}-e^{-2(1+x)}}{x}\,dx.
\]
To verify this, put $m=2N$ and $w_k=a^{2|k-m|}$.
Pair positive and negative $k=n+m$ after subtracting the central
weight $w_0$. The symmetric sum of $w_0/(k+s)$ is
$w_0\pi\cot(\pi s)$ by the partial fraction expansion of the cotangent,
and $w_0\to e^{-2}$. In the rest replace $1/(k+s)$ by $1/k$ for
$k\ne0$. The cost is
\[
 O\left(\sum_{k\ge1}\frac{\min(k/m,1)}{k^2}\right)=o(1)
\]
since successive weights differ by $O(1/m)$ and have modulus at most
one. What remains is $\sum_{k\ge1}(w_k-w_{-k})/k$. This is a Riemann
sum at $x=k/m$ for the displayed integral, because
$m\log a\to-1$ uniformly. The part $k\le\delta m$ is $O(\delta)$
by the successive-difference bound. For $k\ge A m$ with $A>2$,
the geometric estimate on $|a|$ bounds the tail by $O(e^{-A/2})$.
These estimates prove uniform convergence, also with fixed derivatives
on smaller discs by Cauchy's formula.

Consequently \eqref{eq:band-return} and \eqref{eq:band-error}
hold with the new limit
\[
 F(s)=2\pi\left(-c+\frac{\pi e^{-2}\cot(\pi s)+C_0}{4}\right).
\]
Take $c=(\pi e^{-2}\cot(\pi s_*)+C_0)/4$.
The derivative at the zero is strictly negative, and the inward
inequalities persist over a small closed interval of $c$ about this
value. Section~\ref{sec:small-shear-graph} therefore gives the
attracting graphs. It remains to realize these equations without
introducing equilibrium points.

\paragraph{A change of angular coordinate.}
On the unit sphere $|z_1|^2+|z_2|^2=1$ in $\mathbf C^2$ put
\[
 r=2|z_1|^2-1,\qquad \psi=\arg z_1,\qquad \varphi=\arg z_2
\]
where both angles exist. For $r$ positive and small define $\psi$
in terms of the model angle $\theta$ by
\[
 e^{2i\psi}=\frac{e^{2i\theta}-a}{1-a e^{2i\theta}},
 \qquad \psi(0,r)=0 .
\]
Use the increasing lift, which descends to a diffeomorphism of the
circle of length $2\pi$. Put $H=1+2a\cos(2\psi)+a^2$. Then
\[
 \psi_\theta=P_a(2\theta),\qquad
 \psi_r=\frac{a'(r)\sin(2\psi)}{1-a^2},\qquad
 rP_a(2\theta)=H/b .
\]
Change the time by $\dot\theta=b^2 r$ and set
\[
 J=\cos(2\varphi)-r\sin(2\varphi),\qquad
 E=M\big(r^K HJ+cb r^{2K+1}\big).
\]
The resulting formulas on the sphere are
\begin{equation}\label{eq:nonsingular-hopf}
 \dot r=bE,\qquad
 \dot\psi=bH+a'(r)\sin(2\psi)\,E/r,\qquad
 \dot\varphi=b^2+r^{120}.
\end{equation}
We use these expressions globally without inverting the angular
change outside the bands. In complex coordinates the field is
\[
 \dot z_1=z_1\left(\frac{bE}{2(1+r)}+i\dot\psi\right),\qquad
 \dot z_2=z_2\left(-\frac{bE}{2(1-r)}+i\dot\varphi\right).
\]
These are restrictions of real polynomial components. Indeed
$H$ is polynomial since $e^{2i\psi}=2z_1^2/(1+r)$ and $1+r$
divides $a$. Similarly $e^{2i\varphi}=2z_2^2/(1-r)$, so $(1-r)J$
is polynomial. The factor $M$ makes $E$ divisible by both $1+r$
and $1-r$ after this substitution, and $r^K$ divides $E$ as well.
All displayed quotients therefore cancel. Tangency follows on the angle chart and hence everywhere. We check the two axes and their complement. On $z_1=0$ we have $r=-1$, $a=0$, $b=-1$ and $E=0$, hence $\dot\varphi=b^2+r^{120}=2$. On $z_2=0$ we have $r=1$, $a=0$, $b=1$ and $E=0$, hence $\dot\psi=1$. Everywhere off $z_2=0$ the angular speed $\dot\varphi=b^2+r^{120}$ is positive, even at a possible zero of $b$, since $b(0)=2$.
This proves global nonvanishing. The torus $r=0$ is invariant.

On the suspended graphs $r/\rho\to1$ uniformly, by the bounds on
the coordinate change and on the motion during one turn. Thus the
actual time per turn, the integral of $1/(b^2r)$ in $\theta$, is
uniformly comparable to $1/\rho$. This verifies the return-time
ratio used for absolute normal hyperbolicity. The angular changes
are diffeomorphisms on each band, even though their derivatives
need not have uniform bounds across bands. The tori converge in
Hausdorff distance to $r=0$: they lie in shrinking product collars
and project onto the angular torus in $(\psi,\varphi)$.
For the last assertion, in $(\theta,\varphi)$ the projection has
degree one, by suspension of a graph and the near-identity change
on the section. More explicitly, the projection to $\theta$ is a
fibration and the angular projection of a section circle has degree
one, giving degree one on the torus up to orientation. Interpolating
$a$ to zero in the angular change gives a homotopy to that projection.

Finally use stereographic projection from a point with $z_2=0$. There $r=1$, so the pole
stays away from the tori, which lie near $r=0$.
The vector field becomes rational on $\mathbf R^3$, with denominators
powers of $1+|X|^2$ by the inverse stereographic formula. Clearing
them by a common positive power preserves nonvanishing, the tori
and their returns. On a compact collar of $r=0$ this extra multiplier
is bounded above and away from zero, so the same return-time ratio
estimate applies. This gives the asserted polynomial field on
three-space.

For both realizations the argument of Section~\ref{sec:diophantine-tori}
also applies on this single band. Indeed $F_c=-2\pi$ and $F_s$
is bounded away from zero on the band. The return estimates hold
with the same errors in every fixed derivative, and each actual
return duration is smooth in section coordinates for fixed $N$.
Thus for almost every $c$ in the indicated small interval, all
sufficiently late attracting tori are smooth and carry Diophantine
linear flows up to smooth conjugacy in the respective actual times. This proves part (c) of
Theorem~\ref{thm:main}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{9}
\bibitem{ANP} L.~Q.~Arakaki, D.~D.~Novaes and P.~C.~C.~R.~Pereira, \emph{Variation in the number of normally hyperbolic limit tori in 3D polynomial vector fields via time reparametrization and Hopf-zero bifurcation}, NoDEA Nonlinear Differential Equations Appl. \textbf{33} (2026), no.~3, Paper No.~80, \href{https://doi.org/10.1007/s00030-026-01220-4}{doi:10.1007/s00030-026-01220-4}.
\bibitem{GS} A.~Gasull and P.~Santana, \emph{A note on Hilbert 16th problem}, Proc. Amer. Math. Soc. \textbf{153} (2025), no.~2, 669--677.
\bibitem{Counting} D.~D.~Novaes and P.~C.~C.~R.~Pereira,
\emph{A version of Hilbert's 16th problem for 3D polynomial vector fields:
counting isolated invariant tori}, Math. Nachr. \textbf{298} (2025),
709--717, \href{https://arxiv.org/abs/2212.12006}{arXiv:2212.12006}.
\bibitem{NP} D.~D.~Novaes and P.~C.~C.~R.~Pereira,
\emph{Weakly normally hyperbolic invariant tori: persistence and an
averaging principle}, \href{https://arxiv.org/abs/2608.00812v1}{arXiv:2608.00812v1}.
\end{thebibliography}
\end{document}